\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Zeros of finite differences with imaginary step}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}{Conjecture}

\newcommand{\CC}{\mathbb C}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\file}[1]{\texttt{#1}}

\title{Zeros of finite differences with imaginary step}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
For $0\le\theta<\pi$ and real $h\ne0$ let $\Delta f(z)=(e^{i\theta}f(z+ih)-e^{-i\theta}f(z-ih))/(2i)$. Katkova, Tyaglov and
Vishnyakova studied the zeros of $\Delta p$ for polynomials $p$ and closed with four conjectures. We decide them, as far as they are
precise. (1) For a stable polynomial $p$ they expected that $\Delta p$ has no nonreal zeros in the closed right half-plane. This is
false for all $\theta$ and $h$, already in degree $4$. (2) For $p=1+x+\dots+x^n$ they expected that $\Delta p$ is self-interlacing or
$x$ times a self-interlacing polynomial. For $\theta=0$ this is true for all $n$ if and only if $|h|\ge1$. For every
$\theta\ne0$ it is false for small $h$. (3) For almost all $p$ the zeros of $\Delta p$ are simple, as they expected, but there are many more exceptions than
they list. The zeros of $\Delta p$ are simple if those of $p$ lie in a horizontal strip of width at most $|h|$. For $\theta=0$ no
larger width is enough, whereas $2|h|$ had been expected. (4) For complex $p$ the smallest horizontal strip that contains the zeros
becomes strictly smaller, unless all zeros lie on one line. But the gain cannot be bounded from below in terms of the strip.
\end{abstract}

\maketitle

\section{Introduction}

For $0\le\theta<\pi$, a real number $h\ne0$ and a polynomial $f$ let
\[
  \Delta f(z)=\Delta_{\theta,h}f(z)=\frac{e^{i\theta}f(z+ih)-e^{-i\theta}f(z-ih)}{2i}.
\]
This is $\sin\theta\cdot f+h\cos\theta\cdot f'$ plus terms with higher derivatives, so $\Delta$ maps polynomials of degree $n\ge1$ to polynomials of degree $n$ if
$\theta\ne0$, and of degree $n-1$ if $\theta=0$. It maps real polynomials to real ones, and it commutes with translations. If a
polynomial has only real zeros, then the zeros of its image are real and simple. For the reality see P\'olya \cite{Po} and
de Bruijn \cite{Br}. The simplicity is due to Katkova, Tyaglov and Vishnyakova \cite{KTV}, who also studied zeros in strips and
half-planes and more general operators. Before that, Walker \cite{Wa1,Wa2} studied the location and the distances of the zeros of
combinations of translates. For example, if $f$ has only real zeros, then so has $f(x+2ic)+2\lambda f(x)+f(x-2ic)$ for all $\lambda$ in an
interval $[-1,1+\eta]$ with some $\eta>0$ (quoted from the abstract of \cite{Wa2}). The paper \cite{KTV} ends with four conjectures, which
we quote from the preprint. A polynomial is \emph{stable} if all its zeros have negative real part. A real polynomial $f$ is
\emph{self-interlacing} if its zeros are real and simple and strictly interlace the zeros of $f(-z)$.

\begin{conjecture}\label{c1}
If $p$ is stable, then $\Delta p,\Delta^2p,\dots,\Delta^{\deg p-1}p$ have no nonreal zeros in the closed right half-plane.
\end{conjecture}
\begin{conjecture}\label{c2}
For $p(x)=x^n+x^{n-1}+\dots+x+1$ the polynomial $\Delta p$ is self-interlacing, or self-interlacing multiplied by $x$.
\end{conjecture}
\begin{conjecture}\label{c3}
For almost all polynomials $p$ the polynomial $\Delta p$ has only simple zeros. The exceptions are the polynomials
$q(z)(z+inh)^m(z+i(n+2)h)^k$ with $m,k\ge2$.
\end{conjecture}
\begin{conjecture}\label{c4}
The operator $\Delta$ on $\CC[z]$ is zero strip decreasing.
\end{conjecture}

The conjectures were based on calculations. The paper does not restrict $\theta$ and $h$ in them. We shall see that
Conjecture~\ref{c1} is false for all $\theta$ and $h$ (Theorem~\ref{t1}), that Conjecture~\ref{c2} is true for $\theta=0$ and all $n$ if and
only if $|h|\ge1$ (Theorem~\ref{t2}), that the first sentence of Conjecture~\ref{c3} is right and the second one is not
(Theorem~\ref{t3}), and that Conjecture~\ref{c4} is true or false, depending on what is meant (Theorem~\ref{t4}). We found no earlier
work on them. The proofs are short.

Since $\Delta_{\theta,-h}=\Delta_{\pi-\theta,h}$ for $\theta\ne0$ and $\Delta_{0,-h}=-\Delta_{0,h}$, we may assume that $h>0$. The
following formulas are easy to check:
\begin{equation}\label{eq:square}
  \Delta(z^2)=\sin\theta\,(z-h\tan\tfrac\theta2)(z+h\cot\tfrac\theta2)\ \ (\theta\ne0),\qquad
  \Delta_{0,h}(z^2)=2hz,\qquad\Delta_{0,h}(z^3)=h(3z^2-h^2).
\end{equation}

\section{Strips}

\begin{theorem}\label{t4}
Let $p$ be a complex polynomial that is not constant, and let $a$ and $b$ be the smallest and the largest imaginary part of its zeros.
\begin{enumerate}
\item[(a)] If $a<b$, then $a<\im w<b$ for every zero $w$ of $\Delta p$. If $a=b$, then $\im w=a$ for every zero $w$ of $\Delta p$.
\item[(b)] For all $\theta$, $h$ and $\varepsilon>0$ there is a polynomial $p$ of degree $4$ with $a=0$ and $b=1$ such that $\Delta p$
has a zero with imaginary part less than $\varepsilon$ and a zero with imaginary part greater than $1-\varepsilon$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $\Delta p(w)=0$. Then $|p(w+ih)|=|p(w-ih)|$. For every zero $z$ of $p$ we have
\begin{equation}\label{eq:four}
  |w+ih-z|^2-|w-ih-z|^2=4h\,\im(w-z).
\end{equation}
Suppose that $\im w\ge b$. Then no factor of $|p(w+ih)|$ is smaller than the corresponding factor of $|p(w-ih)|$, and all factors
of $|p(w+ih)|$ are positive. Since the products are equal, all the factors are equal, and by \eqref{eq:four} all zeros of $p$ have
the imaginary part $\im w$. This means that $a=b=\im w$. The case $\im w\le a$ is the same with the signs changed.

(b) Let $p(z)=z^2(z-i-R)^2$ with real $R$. For $R\to\infty$ the polynomials $R^{-2}p(z)$ converge to $z^2$, and
$R^{-2}p(z+i+R)$ converges to $z^2$ as well, uniformly on compact sets. By \eqref{eq:square}, $\Delta(z^2)$ has a real zero. By
Hurwitz's theorem $\Delta p$ has a zero near this real zero, and another one near the point that we get from it if we add $i+R$.
\end{proof}

In the sense of (a) the operator is strip decreasing: the smallest closed horizontal strip that contains the zeros becomes strictly
smaller, unless its width is $0$. This is what the calculations in \cite{KTV} showed. The term itself comes from Cardon \cite{Ca}, whom \cite{KTV} cite for the case of
real polynomials. There it means that for every $r>0$ there is an $r_1<r$ such that $|\im z|\le r$ for all zeros of $p$ implies
$|\im w|\le r_1$ for all zeros of $\Delta p$. For real $p$ this is true with $r_1^2=\max(r^2-h^2,0)$, as de Bruijn \cite{Br} proved.
In this sense Conjecture~\ref{c4} is false: for $p(z)=(z-ir)^2$ all zeros of $\Delta p$ have the imaginary part $r$ by (a), and by (b) it does not help to exclude
polynomials with all zeros on a line.

\section{Simple zeros}

\begin{theorem}\label{t3}
Let $p$ be a complex polynomial that is not constant.
\begin{enumerate}
\item[(a)] If the zeros of $p$ lie in a closed horizontal strip of width at most $h$, then all zeros of $\Delta p$ are simple.
\item[(b)] Let $\theta=0$. For every $\varepsilon>0$ there is a polynomial $p$ with zeros in a horizontal strip of width less than
$(1+\varepsilon)h$ such that $\Delta p$ has a multiple zero. For $p(z)=(z-\frac{2ih}{\sqrt3})(z+\frac{ih}{\sqrt3})^2$ the width is $\sqrt3\,h$,
and $\Delta p=3hz^2$.
\item[(c)] Let $n\ge2$ if $\theta\ne0$, and $n\ge3$ if $\theta=0$. The polynomials of degree $n$ for which $\Delta p$ has a multiple zero
form a hypersurface in the space of coefficients.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $\Delta p(w)=0$. By Theorem~\ref{t4}(a) we have $|\im(w-z)|<h$ for every zero $z$ of $p$. So $w\pm ih$ are not zeros of $p$. Let
$\kappa=e^{i\theta}p(w+ih)=e^{-i\theta}p(w-ih)\ne0$. Then
\[
  2i\,(\Delta p)'(w)=\kappa\,\Bigl(\frac{p'(w+ih)}{p(w+ih)}-\frac{p'(w-ih)}{p(w-ih)}\Bigr)
  =\kappa\sum_z\Bigl(\frac1{w-z+ih}-\frac1{w-z-ih}\Bigr),
\]
where $z$ runs through the zeros of $p$ with their multiplicities. The numbers $w-z+ih$ have positive and the numbers $w-z-ih$ negative imaginary part. So every summand has negative
imaginary part, and $(\Delta p)'(w)\ne0$.

(b) The example is $z^3+h^2z$ plus a constant, so $\Delta p=h(3z^2-h^2)+h^3$ by \eqref{eq:square}. For the general statement we may
assume that $h=1$, because $\Delta_{0,h}$ applied to $p(z/h)$ is $(\Delta_{0,1}p)(z/h)$. Let $k\ge2$ be even. We look for $\alpha\in(0,1)$ such that
\begin{equation}\label{eq:alpha}
  \log\frac{1+\alpha}{1-\alpha}=\frac1k\log\frac{b+1}{b-1},\qquad\text{where }b=\Bigl(1+\frac{1-\alpha^2}k\Bigr)^{1/2}.
\end{equation}
For $\alpha\to0$ the left side tends to $0$ and the right side does not. For $\alpha\to1$ we have $b-1\sim(1-\alpha)/k$, so the left side is $\log\frac1{1-\alpha}+O(1)$ and the
right side is $\frac1k\log\frac1{1-\alpha}+O(1)$. Hence there is a solution. Let $p(z)=(z-ib)(z+i\alpha)^k$. Then
\[
  \frac{p(i)}{p(-i)}=\frac{b-1}{b+1}\Bigl(\frac{1+\alpha}{1-\alpha}\Bigr)^k=1,\qquad
  \frac{p'(i)}{p(i)}-\frac{p'(-i)}{p(-i)}=-i\Bigl(\frac2{1-b^2}+\frac{2k}{1-\alpha^2}\Bigr)=0 .
\]
So $p(i)=p(-i)$ and $p'(i)=p'(-i)$, and $\Delta p$ has a multiple zero at $0$. The zeros of $p$ lie in a strip of width $b+\alpha$. For $k\to\infty$ we have
$b\to1$. Moreover, $\frac{b+1}{b-1}=\frac{(b+1)^2}{b^2-1}<\frac{6k}{1-\alpha^2}$ and
$\frac1{1-\alpha^2}\le\frac{1+\alpha}{1-\alpha}$. So \eqref{eq:alpha} gives $(1-\frac1k)\log\frac{1+\alpha}{1-\alpha}\le\frac1k\log(6k)$, and
$\alpha\to0$. For $k=2$ the solution is $\alpha=\frac1{\sqrt3}$, $b=\frac2{\sqrt3}$, the example above.

(c) The image of $p$ has degree $n'=n$ for $\theta\ne0$ and $n'=n-1$ for $\theta=0$, and $n'\ge2$. The linear map $\Delta$ from the polynomials of degree at most $n$ to
those of degree at most $n'$ is surjective. The discriminant is a non-constant polynomial in the coefficients of the image, and therefore also in the
coefficients of $p$.
\end{proof}

A hypersurface has measure $0$, so the first sentence of Conjecture~\ref{c3} is right. The exceptions in the second sentence have two multiple zeros at
a given distance, so they form a set of smaller dimension. Simple exceptions without any multiple zero are $p(z)=z^3+h^2z+c$ for $\theta=0$, with
$\Delta p=3hz^2$ and any $c$ with $4h^6+27c^2\ne0$, and $p(z)=z^2+h^2/\sin^2\theta$ for $\theta\ne0$. In \cite{KTV} the simplicity is
proved for strips of width at most $\frac h2$, for a larger class of operators, and it is supposed that a width less than $2h$ is enough. By (b)
this is not so.

If the zeros are symmetric about a line, the width $2h$ can be enough. Lagarias \cite[Theorem 2.1]{La} proved this for the Riemann
$\xi$-function, whose zeros lie in a strip of width $1$ and are symmetric about its middle line: for every $\theta$ and every step of size at
least $\frac12$ all zeros of the difference lie on this line and are simple. According to the introduction there, de Branges knew this in the
late 1980s. In (a) no symmetry is assumed.

\section{Stable polynomials}

\begin{theorem}\label{t1}
For all $\theta$ and $h$ there is a stable real polynomial $p$ of degree $4$ such that $\Delta p$ has a nonreal zero with positive real part.
\end{theorem}

\begin{proof}
Let $\theta=0$. Since $\Delta_{0,h}$ applied to $p(z/h)$ is $(\Delta_{0,1}p)(z/h)$, we may assume that $h=1$. Let
\[
  p(z)=10z^4+10z^3+20z^2+19z+1,\qquad\Delta p(z)=40z^3+30z^2+9 .
\]
The polynomial $p$ is stable by the criterion of Routh and Hurwitz, because its coefficients are positive and $(10\cdot20-10\cdot19)\cdot19=190>10^2\cdot1$.
The derivative of $\Delta p$ is $60z(2z+1)$. So on the real line $\Delta p$ increases up to $-\frac12$, and to the right of this point its smallest value is
$\Delta p(0)=9$. Hence there is exactly one real zero $r$, and $r<-\frac34$ because $\Delta p(-\frac34)=9>0$. The sum of the three zeros
is $-\frac34$. So the two nonreal zeros have the real part $\frac12(-\frac34-r)>0$.

Let $0<\theta<\pi$, $\alpha=\frac h2\tan\frac\theta2>0$ and $p_y(z)=((z+\alpha)^2+y^2)^2$ with $y>0$. The zeros $-\alpha\pm iy$ of $p_y$ have negative real part.
Now $p_y(w-\alpha+iy)=(w^2+2iyw)^2$, and after division by $-4y^2$ this converges to $w^2$ for $y\to\infty$, uniformly on compact sets. By \eqref{eq:square}
and Hurwitz's theorem $\Delta p_y$ has a zero $w_y-\alpha+iy$ with $w_y\to h\tan\frac\theta2$. Its real part tends to
$\frac h2\tan\frac\theta2>0$, and its imaginary part tends to $\infty$.
\end{proof}

For $\theta=0$ the degree $4$ is the smallest possible one: the image of a polynomial of degree $2$ has one zero, and
$\Delta(z^3+c_2z^2+c_1z+c_0)=h(3z^2+2c_2z+c_1-h^2)$ can have nonreal zeros only with the real part $-\frac{c_2}3<0$.

\section{Geometric sums}

In this section $p(x)=1+x+\dots+x^n$ with $n\ge2$.

\begin{theorem}\label{t2}
Let $\theta=0$. If $h>1$, or if $h=1$ and $n\equiv1,2\pmod4$, then $\Delta p$ is self-interlacing. If $h=1$ and $n\equiv0,3\pmod4$, then
$\Delta p$ is $x$ times a self-interlacing polynomial. If $0<h<1$ and $n\equiv0,3\pmod4$, then $\Delta p$ is neither of the two.
\end{theorem}

Let $q=\Delta p$ and $h\ge1$. For real $a,b$, not both $0$, let $r(x)=a\,p(x)-b\,p(-x)$. The coefficients of $x$ and $x^2$ in $r$ are $a+b$ and $a-b$,
so $r$ is not constant. For real $x$ we have $q(x)=\im p(x+ih)$ and $q(-x)=\im p(-x+ih)=-\im p(-x-ih)$. Hence
\begin{equation}\label{eq:pencil}
  a\,q(x)+b\,q(-x)=\im r(x+ih)=\Delta r(x).
\end{equation}

\begin{lemma}\label{l:circle}
Every nonreal zero of $r$ is simple and has modulus $1$.
\end{lemma}

\begin{proof}
From $p(x)=\frac{x^{n+1}-1}{x-1}$ we get, with $A=a-b$ and $B=a+b$,
\[
  (x^2-1)\,r(x)=\begin{cases}(x^{n+1}-1)(Bx+A)&\text{if $n$ is odd,}\\ A(x^{n+2}-1)+B(x^{n+1}-x)&\text{if $n$ is even.}\end{cases}
\]
For odd $n$, and for even $n$ if $A=0$ or $B=0$, the claim is clear. Let $n=2m$ and $A,B\ne0$, and let $s(x)$ be the polynomial in the second line. It has
degree $2m+2$ and the zeros $\pm1$, and for real $v$
\[
  s(e^{iv})=2i\,e^{i(m+1)v}\sigma(v),\qquad\sigma(v)=A\sin((m+1)v)+B\sin(mv).
\]
At $v_k=\frac{k\pi}{m+1}$, $1\le k\le m$, we have $\sigma(v_k)=(-1)^{k+1}B\sin v_k$. So $\sigma$ has an odd number of zeros in each of the $m-1$ intervals
$(v_k,v_{k+1})$, counted with multiplicity. This gives at least $2(m-1)$ nonreal zeros of $s$ of modulus $1$. Together with $\pm1$ there are $2m$ zeros of modulus $1$, and
two zeros are left. Since $s$ is real and $x^{2m+2}s(1/x)=-s(x)$, a nonreal zero $z$ with $|z|\ne1$ would come with the three other zeros
$\bar z$, $1/z$ and $1/\bar z$. This is impossible. If $\sigma$ had a multiple zero in $(0,\pi)$, it would have at least $m+1$ zeros there: at least three in the
interval $(v_k,v_{k+1})$ that contains the multiple zero and at least one in each of the $m-2$ others, or at least two outside of all of them and at least $m-1$ inside. Then $s$ would have at
least $2m+4$ zeros.
\end{proof}

\begin{lemma}\label{l:real}
All zeros of $\Delta r$ are real. They are simple, except that $0$ can be a double zero if $h=1$.
\end{lemma}

\begin{proof}
By Lemma~\ref{l:circle} all zeros $z$ of $r$ satisfy $|\im z|\le1\le h$. Let $w=u+iv$ with $v>0$. For a real zero $z$ we have $|w+ih-z|>|w-ih-z|$ by
\eqref{eq:four}. For a pair $c\pm id$ of nonreal zeros let $g(y)=|u+iy-c-id|^2\,|u+iy-c+id|^2$ and $U=(u-c)^2$. Then
$g(y)=U^2+2U(y^2+d^2)+(y^2-d^2)^2$ and
\[
  g(v+h)-g(v-h)=8vh\,(U+v^2+h^2-d^2)>0.
\]
So $|r(w+ih)|>|r(w-ih)|$ and $\Delta r(w)\ne0$. Since $\Delta r$ is real, all its zeros are real.

Let $x_0$ be a real zero of $\Delta r$, and suppose first that $r(x_0+ih)\ne0$. Near $x_0$ write $r(x+ih)=R(x)e^{iy(x)}$ with $R>0$ and smooth $y$. Then
$\Delta r=R\sin y$, and
\[
  y'(x)=\im\frac{r'(x+ih)}{r(x+ih)}=-\sum_z\frac{h-\im z}{|x+ih-z|^2}<0,
\]
because no summand is negative and those with $\im z\le0$ are positive. So $x_0$ is a simple zero. If $r(x_0+ih)=0$, then $h=1$, $x_0=0$, and
$i$ is a simple zero of $r$ by Lemma~\ref{l:circle}. Then $r(x+i)=x\,r_1(x)$ with $r_1(0)\ne0$, and the same argument for $r_1$ shows that $\im r_1$ has at most a simple
zero at $0$. So $\Delta r=x\im r_1$ has at most a double zero there.
\end{proof}

\begin{lemma}\label{l:obr}
Let $Q$ be a real polynomial of degree at least $1$ such that for all real $a,b$, not both $0$, the polynomial $aQ(x)+bQ(-x)$ is not identically $0$ and has only real and
simple zeros. Then $Q$ is self-interlacing.
\end{lemma}

\begin{proof}
This is Obreschkoff's argument. If $Q(x)$ and $Q(-x)$ had a common zero $x_0$, we could choose $a$ and $b$ such that $aQ(x)+bQ(-x)$ has the derivative $0$ at $x_0$, a
contradiction. Let $x_1<x_2$ be two neighboring zeros of $Q(x)$. If $Q(-x)$ had no zero between them, the function $Q(x)/Q(-x)$ would be smooth on $[x_1,x_2]$ and $0$ at
both ends. It would have a critical point $x_3$ in between, with a value $t$, and $Q(x)-tQ(-x)$ would have a multiple zero at $x_3$. So there is a zero of $Q(-x)$ between
$x_1$ and $x_2$, and by symmetry there is a zero of $Q(x)$ between any two neighboring zeros of $Q(-x)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t2}]
Let $J=\lfloor\frac{n-1}2\rfloor$. Then
\[
  q(0)=\im p(ih)=h\sum_{j=0}^J(-h^2)^j=h\,\frac{1-(-h^2)^{J+1}}{1+h^2}.
\]
This is $0$ if and only if $h=1$ and $J$ is odd, that is, $n\equiv0,3\pmod4$.

Let $h\ge1$ and $q(0)\ne0$. By \eqref{eq:pencil} and Lemma~\ref{l:real} the polynomials $a\,q(x)+b\,q(-x)$ have only real zeros, and only $0$ could be a multiple zero, of order $2$. At
$0$ the value is $(a+b)q(0)$. It is $0$ only for $b=-a$, and then the polynomial is odd and its zero at $0$ has odd order. So this zero is simple, and $q$ is
self-interlacing by Lemma~\ref{l:obr}.

Let $h=1$ and $q(0)=0$. Then $n\ge3$ and $q=x\,q_1$ with a polynomial $q_1$ of degree $n-2$, and $a\,q(x)+b\,q(-x)=x\,(a\,q_1(x)-b\,q_1(-x))$. By Lemma~\ref{l:real} the second factor has only
real and simple zeros. So $q_1$ is self-interlacing.

Let $0<h<1$ and $n\equiv0,3\pmod4$, so $J$ is odd and $q(0)>0$. Suppose that $q$ is self-interlacing. Then the absolute values of its zeros are different. We order the zeros by decreasing absolute value. The signs alternate:
if two neighbors in this order had the same sign, there would be a zero $-z$ of $q(-x)$ between them, and $z$ would come between them in the order. So the sum of the zeros has the sign of the first one. It is $-\frac{n-1}n<0$, because the leading coefficients of $q$ are
$nh$ and $(n-1)h$. So the first zero is negative, and $\lfloor\frac{n-1}2\rfloor=J$ zeros are positive. Hence $q(0)$ has the sign $(-1)^J=-1$, a contradiction. As
$q(0)\ne0$, it is not $x$ times a polynomial either.
\end{proof}

For $\theta\ne0$ and $h\to0$ the polynomials $\Delta p$ converge to $\sin\theta\cdot p$, which has nonreal zeros. So Conjecture~\ref{c2} is false for small $h$, and no
lower bound for $h$ helps for all $\theta$ at once: for $n=2$ and $\cot\theta=h$ we have $\Delta p=\sin\theta\,(x^2+(1+2h^2)x+1)$, whose zeros are nonreal or both negative. On the other hand, for fixed $n$ and
$\theta\ne0,\frac\pi2$ the conjecture is true for all large $h$. Indeed, $h^{-n}(\Delta_{\theta,h}p)(hx)$ converges to $\Delta_{\theta,1}(x^n)$, which has the zeros $\cot\frac{k\pi-\theta}n$, $1\le k\le n$, and
these strictly interlace the numbers $-\cot\frac{k\pi-\theta}n$.

\section{Programs}

Two programs without shared code accompany this paper. They are written in Python, need no other packages, and run for a few seconds. The program \file{verify.py} computes with fractions. It checks the examples, tests
Theorem~\ref{t2} for $2\le n\le16$ and ten values of $h$ with Sturm chains, and counts the zeros of $\Delta p$ in the right half-plane for the polynomials in the proof of Theorem~\ref{t1}. The program \file{second\_check.py} computes
zeros in floating point and tests Theorems~\ref{t4} and~\ref{t3} on random complex polynomials, the construction in the proof of Theorem~\ref{t3}(b), and Lemmas~\ref{l:circle} and~\ref{l:real}.

\section{Open questions}

Let $\theta\ne0$. What is the largest number $W$ such that the zeros of $\Delta p$ are simple whenever those of $p$ lie in a horizontal strip of width less than $W$? By Theorem~\ref{t3} it is at least $h$, and for
$\theta=0$ it is $h$. For which $h<1$ is the statement of Conjecture~\ref{c2} true if $\theta=0$ and $n\equiv1,2\pmod4$? For $5\le n\le14$ it is true for $h=0.99$ and false for $h=0.8$.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the contents.

\end{document}